%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,tabularx,enumitem}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage[a4paper,textwidth=155mm,textheight=237mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{25,57,77}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Arithmetic Structure of Friedman's TREE Function},pdfauthor={Geir Barstein},pdfsubject={Controlled bad sequences of coloured rooted trees}}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\newcommand{\N}{\mathbb{N}}
\newcommand{\TREE}{\operatorname{TREE}}
\newcommand{\lean}[1]{{\small\normalfont\ttfamily #1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{The Arithmetic Structure of Friedman's TREE Function}
\author{Geir Barstein}
\date{17 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The Arithmetic Structure of\\[4pt] Friedman's TREE Function\par}
\vspace{10pt}
{\large Geir Barstein\par}
{\small Preprint\enspace $\cdot$ \enspace 17 December 2026\par}
\end{center}
\medskip
\begin{abstract}
\noindent
Let $b_0=2$ and $b_{i+1}=2^{b_i}$. For every finite $n\ge3$ we obtain
$\TREE(n)=4b_{h(n)-3}-1$, where $h(n)\ge b_{250}+3$ is a strictly
increasing integer function. We identify $h(n)$ as the next turn after
three successive maxima in restricted tree games. For the upper bound we locate
the first monochromatic tree of each colour. We encode the subsequent
trees using one colour and bounded branching. Further exchanges reduce the
calculation to a problem on triples of natural numbers. Every $\TREE(n)$
for $n\ge3$ is a composite Mersenne number divisible by three.
For $3\le n<m$ the two values have exactly $h(n)-4$ trailing decimal
digits in common. In particular, $\TREE(3)$ ends in
$94460301413731794943$. The numerical value of $h(3)$ remains unknown.
\end{abstract}

\section{Introduction}\label{sec:intro}
In Friedman's tree game one plays a rooted $n$-coloured tree with at most
$i$ vertices at turn $i$. No earlier tree may embed into a later one.
The maximum length of such a play is $\TREE(n)$. Even a very large lower bound says little about its last
digit. We ask which choices
can be postponed until the end of a longest sequence. If only paths
of one colour remain available and all such paths are still allowed
at turn $t$, then the best possible finish uses paths of sizes
$t,t-1,\ldots,1$. The last occupied turn is $2t-1$, independently of the earlier play.

Deedlit proposed this observation in connection with the parity of
$\TREE(3)$ and left optimality open \cite{deedlit}. A separate Lean
development by wrjeremy38-collab \cite{parity} proves oddness in a
numbered meet-tree formulation for three colours. It gives $L=2M-1$ for a maximizing
sequence of length $L$ whose largest tree has $M$ vertices.
Here we study the maximum for every finite palette, using
colour-preserving injections that preserve binary meets and may move
the root. The main question is how far back from the final paths one
can determine an optimal sequence's structure.

\begin{theorem}\label{th:main}
Let $b_0=2$ and $b_{i+1}=2^{b_i}$. For each $n\ge3$ there is a unique
integer $h(n)\ge b_{250}+3$ such that
\[
                     \TREE(n)=4b_{h(n)-3}-1 .
\]
The function $h$ is strictly increasing on this range.
\end{theorem}

\begin{theorem}\label{th:digits}
For $3\le n<m$ and $k\in\N$,
\[
 \TREE(n)\equiv\TREE(m)\pmod{10^k}
 \quad\Longleftrightarrow\quad k+4\le h(n).
\]
The whole family with $n\ge3$ shares exactly $h(3)-4$ trailing
decimal digits. For every $0\le k\le h(3)-4$ its common residue
is $(4b_{k+1}-1)\bmod 10^k$.
\end{theorem}

Simon \cite{mo} asked whether some $\TREE(n)$ with $n>2$ is prime
or some \mbox{$\TREE(n)+1$} with $n>1$ is prime. Under the
conventions below both questions have negative answers
(Corollary~\ref{cor:prime}).

\paragraph{Plan of the proof.}
At each stage a downward-closed class of trees is reserved for last.
An earlier tree outside the class can never embed into a tree inside
it. This gives a lower bound immediately. The difficulty is that a
play which enters the class early may later use a tree too large
to have been played before entry. To obtain the reverse bound we
encode such continuations inside the reserved class. The encoding
must reflect embeddings, and the comparison play must have enough
turns to accommodate the larger codes.

The successive classes are the trees of one colour
(Sections~\ref{sec:coding} and~\ref{sec:removal}), the combs and then
the combs with at most two forks (Section~\ref{sec:exchanges}).
The last class can be analysed exactly using the integer sequences
of Section~\ref{sec:schedules}. Section~\ref{sec:terminal} proves
this final step. Section~\ref{sec:arithmetic} assembles the maxima
and derives the arithmetic consequences. Section~\ref{sec:formal} connects these steps to
the formal statements.

\subsection*{Methodology and declaration of generative AI use}
\addcontentsline{toc}{subsection}{Methodology and declaration of generative AI use}
Geir Barstein initiated and directed the project, posed the questions
about a uniform identity and exact decimal agreement, and coordinated
the comparison of proofs. The author used OpenAI Codex and Anthropic
Claude to develop the mathematical arguments and write the Lean proofs.
Both tools contributed to the three-colour argument and its one-colour
reductions. Claude developed the finite-colour construction presented
here. Codex developed a second implementation, the valuation argument
and the check of the hundred-digit numeral. Claude used the shared
arithmetic lemmas to derive the exact agreement criterion.

Codex drafted and revised the manuscript and assisted with literature
searches and references. Claude and Google Gemini critically reviewed
earlier drafts. The exact model versions used across the research
sessions could not be verified. The author is responsible for the
manuscript. Independent human mathematical review remains open.
The supporting material includes the Lean~4.19.0 sources and a Python
calculation of the decimal suffix (Section~\ref{sec:formal}).

\section{Trees, turns and maxima}\label{sec:game}
Throughout, $\N$ contains zero. A tree is a nonempty finite partially
ordered set with a least element, its root, in which the predecessors
of each vertex form a chain. Write $x\wedge y$ for the greatest common
predecessor of $x,y$. Vertices carry colours from a palette of size
$q$. Siblings are unordered. Following Friedman \cite{lecture,definition},
write $S\preceq T$ when there is an injection $f:S\to T$ such that
\[
 c_T(f(x))=c_S(x),\qquad f(x\wedge y)=f(x)\wedge f(y).
\]
The source root may map to any vertex. For example, a blue singleton
embeds in a red root with a blue leaf. A red root with two blue
leaves cannot embed in a red root whose only child is green and bears
two blue leaves. The meet of those leaves
would have the wrong colour.

A \emph{branch} at a vertex is the subtree at one of its children.
The degree of a vertex will mean its number of children. Since meets
determine ancestry, an embedding either lies entirely in one target
branch or matches the roots. In the latter case it matches the
root colours and assigns distinct source branches to distinct target
branches, with an embedding in each pair. Conversely such embeddings
glue at matching roots. In particular, degree cannot decrease at an
image vertex.

A play from turn $t$ is a sequence $T_0,\ldots,T_{L-1}$ with
$|T_i|\le t+i$, where size counts vertices. It is \emph{bad} if
$T_i\npreceq T_j$ for $i<j$. All plays considered below are bad.
Write $P_q(t,A)$ for the maximum number of moves from turn $t$ using
trees in a class $A$ on $q$ colours. For one colour abbreviate this
to $P(t,A)$ and put $P(t)=P(t,\mathrm{all})$. The next turn after $L$
moves is $t+L$. In particular,
\[
             \TREE(q)=P_q(1,\mathrm{all}).
\]

\begin{lemma}\label{lem:attained}
Every maximum just defined is finite and attained. The same holds
after imposing avoidance of a fixed prefix.
\end{lemma}
\begin{proof}
We recall the minimal bad sequence argument for the labelled tree
theorem \cite{kruskal,NW}. If an infinite bad sequence existed, choose
each successive tree as small as possible subject to an infinite bad
continuation. The collection of its immediate subtrees is well-quasi-ordered.
Otherwise a bad sequence of these subtrees could be thinned to one
with strictly increasing parent indices, since each finite set of
parents contributes only finitely many subtrees. Splice this sequence
in just before its first parent, discarding that parent and the rest.
An earlier tree entering a new term would enter its parent, which was
impossible. The first replacement is smaller, contradicting minimality.

Pass to infinitely many trees of one root colour. List their branches
in any order. Higman's lemma \cite{Higman} yields an earlier list
embedding termwise in a subsequence of a later list. Gluing gives the
excluded tree embedding. Finally, only finitely many trees up to
isomorphism fit any given turn. Unbounded finite lengths would allow
one to choose successively a next term with unbounded continuations,
producing an infinite bad sequence. The empty play is allowed, so a
finite maximum is attained.
\end{proof}

At turn one the tree is a singleton. Its colour can never be used
again, and any play omitting it may follow. Relabelling gives
\begin{equation}\label{eq:opening}
               \TREE(q+1)=1+P_q(2,\mathrm{all}).
\end{equation}
Thus $\TREE(1)=1$ and $\TREE(2)=3$. In the second case the remaining
colour permits an edge followed by a singleton. Choosing the singleton
first ends the play, and every larger tree admits the edge. This
explains the discrepancy with the value $2$ printed in \cite{definition}
for the two-colour case.

\begin{lemma}[Exchange]\label{lem:exchange}
Let $I\subseteq A$ be downward closed in $A$ under $\preceq$.
Suppose that whenever a longest play in $A$ from $t$ first enters
$I$ at turn $j$, every later term outside $I$ has size at most $j$.
With $o=P_q(t,A\setminus I)$ one has
\[
                  P_q(t,A)=o+P_q(t+o,I).
\]
\end{lemma}
\begin{proof}
Keep the prefix before $j$ fixed. Move the remaining outsiders in
front of the insiders, preserving the order in each group. The moved
outsiders fit at turn $j$ or later. Insiders move only later, and no
outsider embeds into an insider. The resulting outside block has at
most $o$ terms, and the inside block may start as late as $t+o$.
This bound also covers a play avoiding $I$ throughout. Conversely
concatenate two attaining blocks in the displayed order. Downward
closure excludes every comparison between the blocks.
\end{proof}

\subsection{Combs}\label{sec:combs}
For one-colour trees we will frequently use the following family. A \emph{comb} is built from a
leaf by adding unary roots and by adding binary roots with a new leaf
as the second child. Call the binary vertices forks. From root to tip,
the word $(a_0,\ldots,a_r)$ records the lengths of the unary runs before,
between and after its $r$ forks. Its size is $1+2r+\sum_i a_i$. Write
$C$ for the combs, $N$ for their complement and use subscripts on $C$
to restrict the fork count.

A tree fails to be a comb precisely when it admits the three-leaf star
or a root with two disjoint two-vertex paths as arms (Figure~\ref{fig:combs}).
Indeed, excluding these two patterns gives degree at most two and at
most one nonleaf child at each vertex. Conversely, each pattern would
require a vertex violating one of these restrictions. Thus $C$ is a
down-set. Embedding preserves distinct forks as distinct branching
vertices. At equal fork count it compares the run lengths
coordinatewise, since all forks must match in order and the intervening
paths must fit. Beyond the last fork either target arm may be used,
and the longer one has length $a_r+1$ in vertices.

\begin{figure}[htb]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(147,27)
\linethickness{0.5pt}
\put(4,17){\line(1,0){54}}
\put(13,17){\line(0,-1){8}}
\put(40,17){\line(0,-1){8}}
\multiput(4,17)(9,0){7}{\circle*{1.65}}
\put(13,9){\circle*{1.65}}\put(40,9){\circle*{1.65}}
\put(4,22){\makebox(0,0){\small root}}
\put(13,22){\makebox(0,0){\small fork}}
\put(40,22){\makebox(0,0){\small fork}}
\put(31,2){\makebox(0,0){\small Comb with runs $(1,2,1)$}}
\put(77,17){\line(1,1){8}}\put(77,17){\line(1,0){8}}\put(77,17){\line(1,-1){8}}
\put(77,17){\circle*{1.65}}\multiput(85,9)(0,8){3}{\circle*{1.65}}
\put(81,2){\makebox(0,0){\small Three-leaf star}}
\put(116,17){\line(1,1){7}}\put(116,17){\line(1,-1){7}}
\put(116,17){\circle*{1.65}}
\multiput(123,10)(0,14){2}{\line(1,0){9}}
\multiput(123,10)(0,14){2}{\circle*{1.65}}
\multiput(132,10)(0,14){2}{\circle*{1.65}}
\put(124,2){\makebox(0,0){\small Two nonleaf arms}}
\end{picture}
\caption{Roots are at the left. The comb has four unary vertices,
two forks and three leaves. The other two trees are the minimal
obstructions to being a comb.}\label{fig:combs}
\end{figure}

We shall also use two sufficient tests for embedding.
\begin{itemize}
\item The comb of $v$ forks and no unary steps admits every comb of
size at most $v$. Match each step to a fresh fork, ignoring the side
leaf at unary steps.
\item A comb of size at most $v$ with $r$ forks embeds wherever there
are $r+1$ successive selected paths of at least $v$ unary steps along
one branch, separated by branching vertices. Use one such vertex
between each two paths and a spare child for its side leaf.
\end{itemize}

\input{schedules}
\input{coding}
\input{removal}
\input{exchanges}
\input{terminal}
\input{arithmetic}
\clearpage
\input{formal}
\clearpage
\input{references}
\end{document}

%% file: schedules.tex
\section{Exact lengths for pairs and triples}\label{sec:schedules}

Give $\N^r$ the coordinatewise order and put $|x|_1=\sum_i x_i$.
A bad sequence $x_0,\ldots,x_{k-1}$ has no $x_i\le x_j$ with $i<j$.
We allow $|x_i|_1\le d+i$ and call $d+i$ the budget at step $i$.
The maximum lengths for $r=2,3$ will be denoted by $p_d,n_d$, respectively.
The distinction between the number of moves and the next budget $d+k$
will matter when we concatenate plays.

These lengths are instances of the bounds of Moreno Soc\'ias
\cite[Prop.~1.1]{Moreno} on Dicksonian sequences, also studied in
\cite{Moreno92}. Indeed, adding the slack $d+i-|x_i|_1$ as a last
coordinate gives a bad sequence in $\N^{r+1}$ of exact degrees $d+i$.
For $d\ge1$ the bound in the notation of Le\'on S\'anchez and
Ovchinnikov \cite[Prop.~2.3]{LST} (see also their corrigendum \cite{corrigendum}) is $k\le A(r+1,d-1)-d$.
Here the relevant Ackermann values are
$A(3,d-1)=2^{d+2}-3$ and $A(4,d-1)=b_{d+1}-3$.
We give the argument to specify the attaining sequences in the original
coordinates and to account for the additive constants.

\subsection{The shadow comparison}

Write $H_n=\{x\in\N^{r+1}:|x|_1=n\}$, with coordinates numbered
$0,\ldots,r$. For $F\subseteq H_n$ put
$\partial^+ F=\{x+e_i:x\in F,\ 0\le i\le r\}$, where $e_i$ is the
$i$th unit vector. We use the following form of Macaulay's
theorem \cite{Macaulay}.

\begin{lemma}\label{lem:monomial-shadow}
If $L$ is an initial segment of $H_n$ in decreasing lexicographic order
and $|L|\le |F|$, then $|\partial^+ L|\le|\partial^+ F|$.
\end{lemma}

\begin{proof}
It suffices to treat equal cardinalities, by enlarging $L$.
We give the compression argument underlying the four-variable case in
the formal proof. Fix $i<j$. In each fibre with all other coordinates
fixed, replace the selected vectors by the same number of vectors with
largest $i$th coordinates. In a target fibre the shadow receives
increments in $i,j$ from the corresponding source fibre and increments
in the other coordinates from neighbouring fibres. A nonempty source
of size $k$ contributes at least $k+1$ vectors by the first two
increments, with equality after compression. Each neighbouring source
contributes its own cardinality. After compression all these contributions
are initial segments of the target fibre, so their union has size equal
to the largest contribution. Thus the shadow cannot grow.
Every nontrivial compression decreases $\sum_{x\in F}\sum_i i x_i$.
At termination the family $G$ is stable under moving one unit from any
later coordinate to an earlier one.

Encode $x\in H_n$ by the $r$-set of bars
\[
 B(x)=\{s_1<\cdots<s_r\},\qquad
 s_j=j-1+\sum_{i=r-j+1}^r x_i .
\]
This is a bijection onto the $r$-subsets of $\{0,\ldots,n+r-1\}$.
The gaps recover the exponents. Moving one unit one place to the left
decrements a single bar, so $\mathcal B=\{B(x):x\in G\}$ is closed
under decreasing a bar without collision. Write $\partial^-\mathcal B$
for the family obtained by deleting one bar in all possible ways. We claim
\[
                  |\partial^+G|=|G|+|\partial^-\mathcal B|.
\]
Indeed, each shadow vector has a unique prescribed predecessor, obtained
by subtracting from its last nonzero coordinate. This predecessor belongs
to $G$ by stability. Hence each $x\in G$ contributes one increment in
coordinate $r$ and one in every coordinate $r-j$ for which the last
$j$ entries vanish, equivalently $s_j=j-1$. These extra increments
correspond bijectively to deletions of such bars. Given any member of
$\partial^-\mathcal B$, restore its least missing nonnegative integer.
The restored set belongs to $\mathcal B$ by closure under decreasing
a bar, and this is the unique restoration for which the inserted bar
satisfies $s_j=j-1$.

The lex segment $L$ is itself stable. Its image is an initial colex
segment, since the first differing exponent determines the last
differing bar in reverse order. The Kruskal--Katona theorem
\cite{KruskalShadow,Katona} minimizes the lower shadow at this segment.
The claim applied to both stable families now proves the inequality.
\end{proof}

\subsection{Greedy play}

Start with $g_d=(d,0,\ldots,0)\in\N^r$. After playing $g_n$, take as
$g_{n+1}$ the lexicographically greatest vector of weight at most $n+1$
strictly below $g_n$ in lexicographic order. Stop upon playing zero.
The sequence is bad by strict lexicographic descent and terminates
because this order on $\N^r$ is well founded.

\begin{lemma}\label{lem:greedy-schedule}
The greedy play has maximum length.
\end{lemma}

\begin{proof}
Homogenize any competing play by adding the slack coordinate.
Just before its move of degree $n$, let $F_n\subseteq H_n$ consist
of the vectors dominating a previous homogenized move. Its next vector
$y$ lies outside $F_n$ and $F_{n+1}=\partial^+(F_n\cup\{y\})$.
For the greedy play let $L_n$ consist of all vectors in $H_n$ whose
first $r$ entries are lexicographically greater than $g_n$.
Initially $F_d=L_d=\varnothing$. Suppose $|F_n|\ge |L_n|$.
Adjoining the padded $g_n$ to $L_n$ gives a lex segment $L_n^+$
of size $|L_n|+1$. Lemma~\ref{lem:monomial-shadow} gives
$|F_{n+1}|\ge|\partial^+L_n^+|$.

If $g_n=0$, this shadow fills $H_{n+1}$ and the competitor cannot
continue. Otherwise it contains $L_{n+1}$. In fact the projection of
any $z\in L_{n+1}$ onto its first $r$ coordinates is lexicographically
at least $g_n$, by the choice of $g_{n+1}$. Subtract one from the
last nonzero coordinate of $z$. If this is the slack coordinate the
projection stays fixed. Otherwise the projection had weight $n+1$,
strictly greater than $|g_n|_1$. The subtraction preserves the
lexicographic inequality even if it erases the first difference,
since in that case the common prefix after subtraction already has
weight $n$. The resulting vector is in $L_n^+$, proving the inclusion.
Induction proves the required comparison for as long as the competitor
continues.
\end{proof}

\begin{lemma}\label{lem:quadrant}
For every $d\ge0$, the maximum length for pairs satisfies
$d+p_d+3=2^{d+2}$.
\end{lemma}
\begin{proof}
The greedy play uses rows with first coordinate $a=d,d-1,\ldots,0$.
If the budget at entry is $a+s$, the row runs from $(a,s)$ down to
$(a,0)$. The $s+1$ moves and the decrease of $a$ give new slack
$s'=2s+2$. Thus $s'+2=2(s+2)$. Initially $s=0$. Counting the final
decrease formally as a step to $a=-1$, the final slack is $d+p_d+1$.
There are $d+1$ doublings.
\end{proof}

\begin{lemma}\label{lem:triple}
For every $d\ge0$, the maximum length for triples satisfies
$d+n_d+3=b_{d+1}$.
\end{lemma}
\begin{proof}
Again take the first coordinate $a$ from $d$ down to $0$.
With entry budget $a+s$ the last two coordinates follow exactly the
greedy pair play of initial budget $s$. Thus the next slack is
$s'=s+p_s+1$, giving $s'+2=2^{s+2}$ by Lemma~\ref{lem:quadrant}.
Starting with $s+2=2=b_0$ and applying this rule $d+1$ times yields
$d+n_d+3=b_{d+1}$, with the same formal last decrease.
\end{proof}

The four-variable comparison and the two parts of the triple calculation
are formalized in \lean{FourLex.upper\_min},
\lean{DynamicLex.antichainBound} and \lean{GreedyClock.exactRun}.

%% file: coding.tex
\section{Encoding survivors by one-colour trees}\label{sec:coding}

Let $1\le q\le J$ and $J\ge64$. Number the colours from $0$ to $q-1$.
A state $P=(P_a)_{a<q}$ consists of one tree $P_a$ for each colour
$a$, pure in $a$ and satisfying $|P_a|\le J$. Call $S$ a \emph{survivor}
at $P$ if $P_a\not\preceq S$ for every $a$. Every branch of a survivor is a survivor
at the same state. Here a branch means the whole subtree at an immediate
child of the root.

Even very small forbidden patterns allow unbounded branching. For
instance, take two colours and forbid the two-vertex chain in each
colour. A root of one colour with arbitrarily many leaves of the
other colour survives. We will need to bound the branching of a
one-colour encoding while carrying bad sequences to bad sequences.

\begin{lemma}\label{lem:compiler}
Put $d=J+3$ and $Q=d^{3qJ+8}$. For each state $P$ there is a map
$\Phi=\Phi_P$ from survivors to one-colour trees such that $\Phi(S)$
has exactly $J+1$ children at the root, at most $d$ children at any vertex,
and $|\Phi(S)|\le Q|S|$. Moreover,
\[
             \Phi(S)\preceq\Phi(T)\quad\Longrightarrow\quad S\preceq T .
\]
\end{lemma}

\begin{proof}
We use the following decomposition throughout. If an embedding sends
the source root strictly below the target root, its entire image lies
in one target branch, since meets determine ancestry. Otherwise the
roots have the same colour and there is an injection of source branches
into target branches, with an embedding for each assigned pair.
Indeed, two distinct source child roots have meet equal to the source
root, so their images lie in distinct target branches. Conversely,
such a family of embeddings glues at equally coloured roots, since
meets between branches are then preserved.

\smallskip
\noindent\emph{Classifying the branches.}
At a survivor root of colour $a$, enumerate the branches of $P_a$ as
$P_{a,0},\ldots,P_{a,m-1}$. Fix the enumeration for each pattern,
giving separate indices even to isomorphic occurrences. We have
$m>0$, since otherwise the root alone would witness $P_a\preceq S$.
Call a branch $B$ of $S$ regular if $P_{a,i}\preceq B$ for every $i<m$,
with the tests made separately. There are fewer than $m$ regular
branches. Given $m$ of them, we could assign one to each $P_{a,i}$
and glue at the root, a contradiction. Thus $J$ places suffice for
all regular branches, however many children $S$ has.

For every other branch $B$ choose an index $i$ with
$P_{a,i}\not\preceq B$. Call $B$ classified with address $(a,i)$.
Replacing $P_a$ by $P_{a,i}$ gives a state $P^{a,i}$ at which $B$
survives. Use $P$ itself for regular branches. The integer
\[
              r=r(P)=6+3\sum_{a<q}|P_a|\le R=6+3qJ
\]
drops by at least three on a replacement. Recursion on the size of
the input tree works for both kinds of branches.

\smallskip
\noindent\emph{Markers.}
Let $M_0$ be a leaf and let $M_{j+1}$ have $d$ branches equal to
$M_j$. Define the rank $\rho(X)$ of a one-colour tree to be the
largest $j$ with $M_j\preceq X$. The maximum exists by size, is
monotone under embedding, and satisfies $\rho(M_j)=j$. If the root
of $X$ has between one and $d-1$ children, then $\rho(X)$ is the
maximum rank of its branches. Indeed, a positive-index marker cannot
match such a root and must embed in a branch. In particular, adding a
unary stem preserves rank, and joining three trees at a new root takes
the maximum of their ranks. Write $U^s X$ for the addition of $s$
unary vertices above $X$ and $[X,Y,Z]$ for the ternary join.

\smallskip
\noindent\emph{Recovering a tag.}
Put $K=q+qJ$ and $h=r-2$. For $0\le t<K$ and $\rho(Y)<h$ define
\[
             I_t(Y)=[Y,U^t M_h,U^{2K-t} M_h].
\]
The item $I_t(Y)$ has rank $h$. At the same state,
\[
            I_t(Y)\preceq I_u(Z)
          \quad\Longrightarrow\quad t=u\ \text{ and }\ Y\preceq Z .
\]
Indeed, descent into $Z$ is excluded by rank. Descent into either
marker arm is excluded by size, since each target arm has at most
$|M_h|+2K$ vertices whereas the source has
$1+|Y|+2|M_h|+2K$. When the roots match, the two source marker arms
must go to the two target arms by rank. The longer source arm has
more than $K$ unary vertices and cannot fit into the shorter target
arm by size. Thus the two arms are distinguished even in an unordered
tree. Comparing their sizes gives $t\le u$ and $2K-t\le 2K-u$,
and the remaining branches give $Y\preceq Z$.

\smallskip
\noindent\emph{Recovering a list.}
Let $\epsilon$ denote the empty list and $xA$ the list obtained by
prepending $x$ to $A$. With $D=M_{r-1}$, encode a list of items by
\[
          L(\epsilon)=D,\qquad L(xA)=[x,L(A),D].
\]
Every list code has rank $r-1$, and a nonempty list code is larger
than $D$. We claim that $L(A)\preceq L(B)$ assigns the items of $A$
to a subsequence of $B$, each embedding in its assigned item.
Induct on the length of $B$. The empty source is immediate, and a
nonempty source excludes an empty target by size. For two nonempty
lists, descent can only be into the target tail, since the first
item has lower rank and $D$ is too small. In this case skip the
target's first item and apply induction. In a root match, the source
tail and $D$ take the two target branches of rank $r-1$, so the first
items compare. A nonempty source tail is too large for $D$ and must
embed in the target tail, where induction applies. An empty source
tail needs no further assignments.

\smallskip
\noindent\emph{Assembling the code.}
Give $\Phi_P(S)$ a new root with $J$ side branches and one further
branch called the header. Use the codes $\Phi_P(B)$ of all regular
branches as side branches and fill the unused places with copies of
$M_r$. The header is the list code whose first item is $I_a(M_0)$,
followed, in any fixed enumeration of the classified occurrences, by
one item
\[
                  I_{q+aJ+i}\bigl(\Phi_{P^{a,i}}(B)\bigr)
\]
for each branch $B$ classified with address $(a,i)$. The address
tags lie in $[q,K)$ and determine both indices because $i<J$.

Induction on $|S|$ now gives $\rho(\Phi_P(S))=r$ for every state.
Indeed, each classified payload has rank at most $r-3$ by the drop
on replacement, and the opening payload has rank zero. Thus the item
construction applies, the header has rank $r-1$, and each side
branch has rank $r$. The root has $J+1<d$ children. In particular
$\Phi_P(S)$ is strictly larger than $M_r$, since even one side
branch contains an embedding of $M_r$. All vertices obey the degree
bound by construction.

\smallskip
\noindent\emph{Reflecting an embedding.}
Induct on $|T|$, allowing the state and source to vary. Suppose
$\Phi_P(S)\preceq\Phi_P(T)$. If the source root moves down, the
whole code must embed into a single target branch. The header is
excluded by rank and a padding marker by size. Thus the target
branch is $\Phi_P(B)$ for a regular branch $B$ of $T$. Induction
gives $S\preceq B\preceq T$.

In a root match, the $J$ source side branches have rank $r$ and
exhaust the $J$ target side branches. A regular code exceeds the size
of a padding marker, so regular branches are assigned injectively to
regular branches. Induction gives the corresponding input embeddings.
The headers must compare. The subsequence assignment and tag recovery
match the opening items, the only ones with tags below $q$. Thus
the input roots agree in colour. Each classified branch is assigned
to a distinct classified branch of the same address $(a,i)$, with
its payload embedding in the target payload. Both payloads use
exactly the state $P^{a,i}$, so induction again gives the input
embeddings. The two assignments have disjoint ranges and glue at
the input roots.

\smallskip
\noindent\emph{Size accounting.}
All markers used have at most $B=2d^R$ vertices, by summing the
geometric series. A list cell, excluding its payload and tail, costs
at most $E=2+3B+2K$ vertices, accounting for two ternary roots,
three markers and the two stems. Charge each input vertex for its
code root, at most $J$ padding markers, the list terminator, the
opening cell and its leaf. Charge each edge to a classified child
for one further cell. All recursive codes are counted exactly once.
For $N=|S|$ this gives
\[
 |\Phi_P(S)|\le N\bigl(2+(J+1)B+E\bigr)+(N-1)E .
\]
Since $K=q(J+1)\le 2qJ\le 2^{qJ+1}\le d^R$, we have $2K\le B$
and $E\le 6B$. The displayed bound is at most $N(J+17)B$.
Finally $2(J+17)\le d^2$, giving $|\Phi_P(S)|\le N d^{R+2}=NQ$.
\end{proof}

%% file: removal.tex
\section{Removing all but one colour}\label{sec:removal}

Let $q\ge2$ be the number of colours left after the opening singleton.
Fix one of these colours $c$. Call a tree \emph{pure in $c$} if all
its vertices have colour $c$, and write $A_c$ for the other trees.
Define
\[
                        W_c=2+P_q(2,A_c).
\]
Transposing two colours preserves every embedding and every size,
so $W_c$ is independent of $c$. Write $W$ for this common turn.
After a play attaining $W$ all trees pure in $c$ are still available.
The aim is to show that entering the pure class earlier cannot improve
the endpoint.

\subsection{A lower bound on the turn of entry}

\begin{lemma}\label{lem:marked}
For every $q\ge2$ one has $W\ge b_{250}+3$.
\end{lemma}
\begin{proof}
Use two colours $A=c$ and $B\ne c$, keeping a $B$ in every tree.
Write $X(T_1,\ldots,T_s)$ for a root of colour $X$ with the given
branches, and write a lone colour for a leaf. Let $D(x,z)$ have $x$
unary $A$ vertices above an $A$ root whose branches are a $B$ leaf
and a path of $1+z$ vertices of colour $A$. On turns two to seven play
\[
 B(B),\quad A(B,B),\quad D(1,0),\quad D(0,2),\quad D(0,1),\quad D(0,0).
\]
The sizes are $2,3,4,5,4,3$. The first tree requires two comparable
$B$ vertices and the second requires two distinct ones. Between
$D$ trees the unique forks must match, so comparison requires
coordinatewise comparison of $(x,z)$.

Starting at turn eight, use paths $A^{a+1}BA^b$ in root-to-tip order.
The unique $B$ fixes the split, so comparison is coordinatewise in
$(a,b)$. The size is $2+a+b$. No earlier tree enters such a path,
by the number of $B$ vertices or by branching. With $d=6$,
Lemma~\ref{lem:quadrant} gives $247$ moves, reaching turn $255$.

Now add a unary $B$ root above an all-$A$ two-fork comb with runs
$(x,y,z)$. The cost is $6+x+y+z$, and again comparison reflects the
three coordinates. The previous paths and $D$ trees require an $A$
above a $B$, while the two opening trees require two $B$ vertices.
Thus Lemma~\ref{lem:triple} with $d=255-6=249$ gives next turn
$255+n_{249}=b_{250}+3$. All terms belong to $A_c$.
\end{proof}

\subsection{The last first occurrence}

Choose a longest play from turn two on the $q$ remaining colours.
Every colour has a pure term. Otherwise we could append the singleton
of a missing pure colour, since any tree embedding into that singleton
would itself be pure in that colour. Let $j$ be the latest of the
first pure turns, and let $c$ now denote its colour. There are $q$
distinct first pure turns in $[2,j]$, so
\begin{equation}\label{eq:palette}
 q\le j-1.
\end{equation}
For each colour $a$ the first pure term $P_a$ has size at most $j$.
Every term strictly after turn $j$ avoids all $P_a$. In particular
these terms are survivors in the sense of Section~\ref{sec:coding}.

\begin{lemma}\label{lem:prune}
If some $S\in A_c$ strictly after turn $j$ has $|S|>j$, then $W\ge2j$.
\end{lemma}
\begin{proof}
Protect a vertex of $S$ of colour different from $c$. Delete an
unprotected leaf whenever possible. If the only leaf is the protected
vertex, the tree is a path. Unless it is a singleton, remove its root.
Each deletion preserves the meets of the remaining vertices. In the
second case the new root maps strictly below the old root, as permitted.

Keep the resulting trees of sizes $j,j-1,\ldots,1$. Each lies in $A_c$
and embeds in $S$, so none admits a tree of the prefix strictly before
$j$. Their decreasing sizes give a bad sequence. They can replace
the play starting at turn $j$, reaching $2j$ using only $A_c$.
\end{proof}

\subsection{A one-colour comparison play}

The linear factor in Lemma~\ref{lem:compiler} can be large. We first
construct a sequence that reaches the turn needed to use the code.
The sequence must stay incompatible with every code that follows it.

\begin{lemma}\label{lem:fans}
Set $J=\max(64,j)$, $d=J+3$ and $Q=d^{3qJ+8}$.
If $W\ge2J$ and $q\le J$, a one-colour play from $W$ can reach
a next turn at least $Q(j+2)$ with every term containing a vertex
of degree $d+1$.
\end{lemma}
\begin{proof}
Give a vertex $d$ leaf branches and one further branch equal to a
one-fork comb with runs $(x,y)$. Add $s$ unary vertices above this
vertex, for $s=1$ or $0$. The size is $s+d+4+x+y$. An embedding
must match the unique vertices of degree $d+1$. It must then send
the one-fork branch into the only nonleaf branch. Thus within a fixed
$s$ comparison reflects the pair $(x,y)$. A term with $s=1$ cannot
enter one with $s=0$, since the image of its high-degree vertex would
need a strict ancestor.

Use $s=1$ first. The initial budget for the pair is
$e=W-(d+5)=W-(J+8)$. Lemma~\ref{lem:quadrant} gives next turn
$d+5+2^{e+2}-3$. With $s=0$ the new pair budget is therefore
$e'=2^{e+2}-2$. Applying the same lemma again gives next turn
\[
                  d+1+2^{\,2^{e+2}} .
\]
Here $e\ge J-8$. Also $d\le2^J$ and $4J^3\le2^{J-6}$ for $J\ge64$,
the latter by induction since $(1+1/J)^3<2$. It follows that
\[
 Q(j+2)\le d^{3qJ+9}\le 2^{J(3qJ+9)}
      \le 2^{4J^3}\le 2^{\,2^{e+2}} .\qedhere
\]
\end{proof}

\begin{theorem}\label{th:removal}
For $q\ge2$ the unrestricted next turn is
\[
                   \TREE(q+1)+1=W+P(W).
\]
\end{theorem}
\begin{proof}
For the lower bound follow the opening singleton by a play attaining
$W$ for $A_c$, then by a longest one-colour play from $W$ painted $c$.
No earlier tree can enter the last block.

For the reverse inequality use the longest play and colour chosen
above. If every later member of $A_c$ fits at $j$, the reordering
in Lemma~\ref{lem:exchange} gives the upper bound for this play.
Otherwise Lemmas~\ref{lem:marked} and~\ref{lem:prune} give
$W\ge2\max(64,j)$. Use Lemma~\ref{lem:fans} and \eqref{eq:palette}
to begin a fresh one-colour play at $W$. Write $T_0,\ldots,T_{L-1}$
for the original terms strictly after turn $j$. Apply
Lemma~\ref{lem:compiler} to their forbidden patterns. In place of $T_i$
append the $Q$ terms
\[
    U^{Q-1}\Phi(T_i),\ U^{Q-2}\Phi(T_i),\ \ldots,\ \Phi(T_i).
\]
The first term in this block has size at most
$Q(j+1+i)+Q-1<Q(j+2)+Qi$, and the block starts no earlier than
$Q(j+2)+Qi$. Within a block the sizes decrease. Between blocks an
embedding restricts to one of the source code into the target code:
the source code root has $J+1\ge2$ children, so it cannot land on a
unary stem. Reflection would give an embedding between the original
terms. Finally all new trees have degree at most $d$, excluding every
earlier comparison tree of Lemma~\ref{lem:fans}.

The comparison play reaches at least $Q(j+2)+QL\ge j+1+L$, the latter
being the original next turn. It uses only one colour from turn $W$,
so its endpoint is at most $W+P(W)$. Equation~\eqref{eq:opening}
now gives the claimed equality.
\end{proof}

%% file: exchanges.tex
\section{From arbitrary trees to combs with at most two forks}\label{sec:exchanges}

We now work entirely with one-colour trees.
Our first goal is to put all noncombs before the first comb in some
longest play. The difficulty is that postponing a noncomb could make
a larger tree affordable. We show that after the first comb all
remaining trees can be described by boundedly many integers.
Reducing the number of unbounded entries then lets us replace the
entire suffix by combs whenever postponement would buy a larger
noncomb. This would strictly increase the length.

\subsection{Two restrictions forced by the first binary move}

Put $E_0(t)=t$, $E_{i+1}(t)=2^{E_i(t)}$. A parametrization reflects
order if comparison of its trees implies coordinatewise comparison
of the parameters. This direction suffices to transport a bad sequence.

\begin{lemma}\label{lem:sorted-supply}
Suppose a family reflects order on $1\le x\le y\le z$ and its members
have size at most $c(1+x+y+z)$, where $c=2^{16}$. From any turn
$t\ge 2^{999}$ the family admits a play ending with next turn
strictly greater than $E_{12}(t)$.
\end{lemma}
\begin{proof}
Use layers $x=26,25,\ldots,1$. For a layer starting at $s$ put
$B=8c$, $A=256c^2$, $m=\lfloor s/A\rfloor$ and $H=x+Bm$.
Take rows $y=H-1,\ldots,x$ in blocks of $B$. For a block starting at
$r$, use in \emph{each} row the values $z=H+\lfloor r/B\rfloor,\ldots,H$.
This is descending lexicographic order. All costs in the block are at most
\[
 c(1+3x+2Bm+r/B)\le 79c+s/16+r/8\le r.
\]
The block has $B(1+\lfloor r/B\rfloor)>r$ terms, so a layer reaches
at least $s2^m$. For $m\ge256$ one has $2^m\ge A^2(m+1)$ by induction.
Thus the next layer starts at or above $A(s+1)$, and the pair reaches
at least $2^s$. Thirteen pairs suffice.
\end{proof}

A binary tree has at most two children at every vertex. We need the
following encoding even for avoiders of arbitrarily high degree.

\begin{lemma}\label{lem:binary-code}
Let $p$ be binary, $|p|\le H$, $H\ge64$. Trees $T$ with
$p\not\preceq T$ admit binary codes with a branching root, of size at most
$q(H)|T|$, $q(H)=(H+2)^{8H}$. An embedding of codes implies an embedding
of the corresponding trees.
\end{lemma}
\begin{proof}
Let $M_i$ be the complete binary tree of height $i$ in edges. Define
rank as the largest $i$ with $M_i$ embedding. Joining two children to
a root gives the larger child rank if the ranks differ, and one more
than their common rank otherwise. This follows by considering whether
the marker root matches the new root or descends. A unary stem leaves
rank unchanged.

Encode a list of entries of rank below $R$ by ending it with $M_R$
and successively joining each entry and the encoded tail under a new
root. All tails have rank $R$. An embedding of lists yields a
subsequence match of entries. A nonempty list is too large to enter
the terminator, and descent into an entry is excluded by rank.
Descent into the tail skips an entry. At matched roots the tail must
go to the tail, so the entries match. Iteration proves the assertion.

Induct on $|p|$, the one-vertex case having no avoiders. At a vertex
of $T$, follow a child into whose subtree each immediate child pattern
of $p$ embeds separately, if one exists. For unary $p$ none can exist,
and for binary $p$ with
two children there cannot be two, since they would realize $p$.
This gives a spine starting at the root. At each position list all
other children in any fixed order. Each misses a child pattern $p_i$
of $p$, with $i\in\{0,1\}$, and so has a recursive code $Y$ for that
pattern. Make one choice if both are missed.

Set $a=6|p|-5$. Our inductive rank bound is $a+3$. For a proper child pattern
the parameter $a$ drops by at least six, so $Y$ has rank below $a$. Write $[X,Y]$ for a root with children $X,Y$ and $U^j$
for adding $j$ unary roots. Encode the side child by
\[
 [D_i,Y],\qquad D_i=[U^iM_a,U^{4-i}M_a].
\]
The tags $D_i$ have equal size, rank $a+1$ and distinct unordered
pairs of stem lengths. An equal-size embedding is a bijective meet
map and hence an isomorphism, so tags compare only for identical $i$.
An item cannot descend into a target tag by size, or into a payload
by rank. A root match must send tag to tag, leaving a payload
comparison for the same pattern. Items have rank $a+1$. Encode the
side list at each position with terminator $M_{a+2}$ and the list
of positions with terminator $M_{a+3}$. This proves the rank bound
and gives a branching root even for a single spine position. The two
subsequence matches give ordered spine positions and distinct side
branches at each matched position. Recursive embeddings into those
branches are disjoint from the continuing target spine. Together with
the spine match they preserve all meets, including those between a
side branch and a later position.

Every marker has size at most $B_H=2^{6H+2}$. Across recursive calls
each original vertex is a spine position exactly once. Charge it one
outer list join and its side terminator, and allow one outer terminator
per position. Each side attachment costs at most $8+2B_H$ further
vertices, counting the inner list join, item and tag outside the
recursive payload. There are fewer attachments than positions.
This proves the size bound since $9+4B_H\le2^{6H+5}\le q(H)$
(compare \lean{BinaryNative.lemma4}).
\end{proof}

Fix a longest play from $W\ge2^{999}$ whose first comb occurs at turn $v$. We call this comb the cut.
It has a first binary tree $p$ at some $h\le v$. For $Q$ either a
cherry (a root with two leaves) or a three-vertex path, let $I_Q$
be the down-set generated by roots with any number of copies of $Q$
as arms. We claim the prefix strictly before $h$ meets each $I_Q$.

Otherwise at $h$ use a root with $3+x$ copies of $Q$, $y-x$ two-vertex
paths and $z-y$ leaves. Its degree forces the root match. Counting
three-vertex arms, nonleaf arms and all arms gives respectively
$3+x,3+y,3+z$. These nonbinary trees belong to the untouched down-set,
since both choices of $Q$ admit a two-vertex path. Their size is
$10+x+y+z$, so Lemma~\ref{lem:sorted-supply} applies. Its next turn exceeds
$q(h)(h+2)$, since $(8h+1)\log_2(h+2)\le2^h$. Now replay each move
strictly after $p$ by the binary code of Lemma~\ref{lem:binary-code}
with $H=h$, in a block of $q(h)$ variants bearing additional unary
stems of lengths $q(h)-1,\ldots,0$. The block for the original turn
$h+1+i$ fits from $q(h)(h+2+i)$. The variants decrease in size, and
between blocks a branching code root must map below the target stem,
so a forward comparison would compare original moves. No preceding
nonbinary term enters a binary code. The replacement more than
recovers the omitted move $p$, contradicting maximality. This proves
the claim (compare \lean{BinaryFunding.bothHits}).

\subsection{A finite description after the first comb}

Write $\pi$ for the prefix strictly before $v$ and $R$ for the list
strictly after $v$. A tree is \emph{available} if no member of $\pi$
embeds in it. This includes every term of $R$.

\begin{lemma}\label{lem:chart}
Put $Z=(2v+1)^{v+1}$. Each member $T$ of $R$ has a tag below
$K_0=4^{Z+1}$ and $D_0=3Z$ nonnegative coordinates of sum at most
$|T|$. Equal tags and coordinatewise increase imply embedding.
\end{lemma}
\begin{proof}
At the root compress a maximal run of $k$ unary steps. At its base
record the numbers $\ell,e$ of leaf and two-vertex child subtrees.
List all remaining child subtrees in an arbitrary order and recurse
on them. The result is an ordered tree of records, each with three
slots $(k,\ell,e)$. The slots charge disjoint vertices, using just
one vertex from each two-vertex arm. For identical ordered shapes,
increasing the slots permits a match at every base, extending unary
paths and injecting each class of arms into its counterpart.

Each remaining child contains a cherry or a three-vertex path.
For each $Q$ the prefix contains a tree of size at most $v$ in $I_Q$.
Its embedding uses at most $v$ copies of $Q$, so it already enters
the fan with $v$ copies. Thus at any vertex fewer than $v$ children
can contain $Q$. The record tree has branching at most $2v$.
Every descent to a new record passes a base with at least two children.
A path of $v$ descents therefore admits the comb of $v$ forks and
no unary steps, and hence the cut at $v$, a contradiction. The number
of records is bounded by $\sum_{i=0}^v(2v)^i\le Z$. Writing one bit
on entering and one on leaving each record encodes the ordered shape
by a balanced parenthesis word. There are at most
$\sum_{n=1}^Z4^n<K_0$ possibilities. Read the slots in preorder and
pad by zeros to length $D_0$ (see \lean{NativeChartTheorem.charts}).
\end{proof}

For any such description with $K$ tags and $D$ coordinates, replace
a term with tag $i$ and vector $\mathbf a$ by the comb with runs
\[
                 (i,K-1-i,\mathbf a).
\]
These combs have $D+1$ forks and cost at most $|T|+K+2D+2$.
Comparison forces equal tags and thus compares the original terms.
Consequently $R$ can be replayed from $v+1+K+2D+2$ after any available
bad continuation of $\pi$ consisting of noncombs that reaches this
turn. For $K_0,D_0$ this threshold is less than $E_{12}(v)$.
Indeed $\log_2 Z\le 2v^2$, so $K_0,D_0\le E_4(v)$.

It follows that \emph{every} family of noncombs satisfying
Lemma~\ref{lem:sorted-supply} has some member admitting a term of
$\pi$. Otherwise play the family from $v$ and replay $R$ by the
preceding construction. No noncomb enters a replay term, so this
would beat the longest play. The family may depend on $R$.

\subsection{How many slots can be large?}

Let $r$ be the fork count at the cut, $d=\max(2,r)$ and $L=4v+256$.
A large slot has value strictly greater than $L$.

\begin{lemma}\label{lem:dimension}
Each term of $R$ has at most $d$ large slots.
\end{lemma}
\begin{proof}
Suppose a term $T$ has more. If all large slots are unary runs along
one branch, the second embedding test in Section~\ref{sec:combs}
realizes the cut in $T$. Otherwise select three large slots, including
a fan slot ($\ell$ or $e$) if present, and otherwise including two
unary runs in incomparable records. There are at least three since
$d\ge2$. We build a family of noncombs from these marks.

\smallskip
\noindent\emph{Keeping the branches that separate the marks.}
Distinct marks can lie at the same base. Discard records with no mark at or below them. Suppress each unmarked
record with just one retained child, keeping its continuation. Keep
the bases of the marked records and all remaining joins. At a base
with a fan mark add three fixed leaf children. At a base with only a
unary mark and exactly one retained child, add a fixed leaf as
second child. A terminal base with only a unary mark is a leaf.
All other slots are erased. There are at most three marked bases and
at most two unmarked joins, since each such join separates at least
two nonempty groups of marks. At most nine fixed leaves were added.
Thus at most $14$ vertices are fixed, and no fixed base has exactly
one child.

\smallskip
\noindent\emph{Varying three parameters.}
Assign the marks distinct indices $0,1,2$ and take
$1\le p_0\le p_1\le p_2$. Set $M=1024$. A unary mark $i$ inserts
$Mp_i$ unary steps immediately above its base. A single fan mark $i$
adds $Mp_i$ leaves, even when the original slot counted two-vertex
arms. For two fan marks $a<b$ at one base, add $Mp_a$ two-vertex
arms and $M(p_b-p_a)$ leaves. Each resulting tree costs at most
$14+2M\sum_i p_i$. A marked fan has degree at least three. In the
other case two incomparable long runs give two nonleaf arms at their
common ancestor. Thus all the trees are noncombs.

\smallskip
\noindent\emph{Recovering inequalities without ordering siblings.}
Decompose any tree at its first nonunary base, and recurse on the
children. At each base record the length of its incoming unary run,
the number of children and the number of nonleaf children. For $k\ge1$
let $\sigma_k$ count the entries at least $Mk$ across all bases.
For our trees,
\[
                   \sigma_k=\#\{i:p_i\ge k\}.
\]
Indeed, at a double fan the two degree counts have variable parts
$Mp_b$ and $Mp_a$, respectively. At a single fan only total degree
has a variable part. The fixed additions are below $M$, and extra
two-vertex arms contribute only runs of length one.

These scores are monotone under embedding between trees with equal
numbers of branching vertices. To see this, each source branching
vertex must map to a distinct target branching vertex. Equality makes
this a bijection. For paths the assertion is immediate. Otherwise
the first branching vertices must match, since descent would miss
the first target branch point. The incoming runs therefore compare
by length. The injection on children compares both degree counts,
since nonleaf subtrees need nonleaf targets. Each paired child subtree
has equal branching count on both sides, as any surplus would violate
the bijection. Induction on the child subtrees and nonnegativity on
unmatched children prove monotonicity. The branching count is constant
in this family, since the added paths and two-vertex arms contain
no branching vertex. If $p_i>q_i$ for some sorted index $i$, taking
$k=p_i$ would give $\sigma_k(p)\ge3-i>\sigma_k(q)$. Thus embedding
implies all three coordinate inequalities. This is the role of equal branching count in
\lean{MarkedReflection.thresholds}.

\smallskip
\noindent\emph{Returning to the actual term.}
The preceding family satisfies Lemma~\ref{lem:sorted-supply}, so some
$X$ in $\pi$ embeds into one of its members. The parameters might be
arbitrarily large. Cap each variable unary length and each multiplicity
of added arms of a given kind at $v$, leaving fixed children untouched.
The embedding of $X$ survives. On a shortened path retain the used
positions in order, and in each shortened collection of arms inject
the used arms into the retained copies. At most $|X|\le v$ positions
or arms are used in each case. This preserves meets because distinct
arms stay distinct and their base stays fixed.

The capped tree embeds into $T$. Each marked run has room. A single
large fan slot supplies the capped leaves and three fixed leaves,
shortening edge arms if necessary. At a double fan the two large slots
supply the two kinds separately, with room for the fixed leaves.
A unary base with one continuation has a spare child in the original
record, since that base was nonunary. At joins the retained branches
remain distinct, and suppressed records are passed by descent.
These choices recursively give the embedding
(compare \lean{FramePruneNative.extraction}). Hence $X\preceq T$,
contrary to the history.
\end{proof}

\begin{proposition}\label{prop:noncomb}
For $W\ge2^{999}$ and $u=W+P(W,N)$,
\[
                   P(W)=P(W,N)+P(u,C).
\]
\end{proposition}
\begin{proof}
Refine the tag of Lemma~\ref{lem:chart} by recording each small value
or a symbol for a large slot. Keep just the large values in order,
padding to length $d$ by Lemma~\ref{lem:dimension}. We may take
$K=K_0(L+2)^{D_0}\le E_6(v)$, using $K_0,D_0\le E_4(v)$ and
$\log_2 K\le \log_2 K_0+D_0\log_2(L+2)$. The same comparison and
sum bounds hold.

Suppose a later noncomb has size greater than $v$. Protect the image
of one of the two obstructions of size at most five. Remove unprotected
vertices one at a time, deleting leaves or contracting unary vertices.
If an unprotected branching vertex remains with no deletable descendant,
its distinct child subtrees each contain protected vertices, forcing
their meet to be protected as well. This proves that pruning can
continue to the obstruction. All resulting trees are available, so
playing sizes $v$ down to the obstruction in descending order gives
at least $v-4$ extra noncomb moves. Let $g$ be the maximum such
continuation length from $v$ and use an attaining continuation.

At $v+g$ play combs with $d+2$ forks and runs $(x,y,z,0,\ldots,0)$.
Put $m=2d+5$. Their cost is $m+x+y+z$, and their order is the
ordinary product order. By Lemma~\ref{lem:triple}, the next
turn reached is
\[
 v+g+n_{v+g-m}=m-3+b_{v+g-m+1}.
\]
Since $2d+1\le v$, we have $m\le v+4$ and $v+g-m+1\ge v-7$.
Now $b_{v-7}\ge E_8(v)$ since $b_{v-15}\ge v$.
This exceeds $v+1+K+2d+2$. Replay $R$ by the refined codes.
Their $d+1$ forks exclude the preceding $d+2$-fork terms, and
the earlier noncombs are excluded throughout. The next turn strictly
exceeds the original one, a contradiction. Lemma~\ref{lem:exchange}
therefore applies to $C$ (see \lean{GlobalComb.exchange}).
\end{proof}

\subsection{Separating combs at the third fork}

From now on take $u\ge4096$ and play in $C$. In a longest play with
a first member of $C_{\le2}$ at turn $j$, call the part strictly after
$j$ the suffix. We estimate its length twice, first to show that $j$
is large compared with $u$, then to rule out large later outsiders.
Both estimates must allow arbitrary interleaving of the different
types of words.

\begin{lemma}\label{lem:sheets}
Suppose each suffix term is assigned to one of $k$ copies of $\N^2$
(\emph{sheets}) or $\ell$ copies of $\N$ (\emph{lines}). On each copy
coordinatewise increase implies embedding, and every coordinate is at
most the turn at which it occurs. If
\[
 B\ge128,\qquad j+1\le B,\qquad k\le B,\qquad \ell\le 2B,\qquad
 B\le b_a,
\]
the next turn after the suffix is at most $b_{a+k+2}$.
\end{lemma}
\begin{proof}
An interval starting at $t$ using only $L$ lines ends with next turn
at most $(t+1)2^L-1$. Indeed, a line first visited at $s$ has at most
$s+1$ visits in the interval, by strict decrease. Order the lines by
first visit. If the preceding lines have $m$ visits altogether, the
new line starts no later than $t+m$, so adding its visits at most
doubles $t+m+1$.

After the first visit $(p,q)$ to a sheet, every later visit $(x,y)$
has $x<p$ or $y<q$. Within this sheet assign it to the line $(0,x)$
with rank $y$ if $x<p$, and otherwise to the line $(1,y)$ with rank $x$.
Use distinct sets of lines for different sheets.
This introduces at most $p+q$ lines. Split the suffix just after each
first sheet visit, counting a possible trailing segment. An interval
starting at $t$ has at most $2B+2kt\le4Bt$ available lines, since
every previously opened sheet contributed at most $2t$. Including
the possible opening at the end, the next turn is at most
$(t+1)2^{4Bt}\le2^{8Bt}$.

Put $A=8B$. Initially $A(j+1)+A\le8B(B+1)\le2^B\le b_{a+1}$.
At a step from $t$ to $t'$ we have
$At'+A\le A2^{At}+A\le2^{At+A}$ since $2A\le2^A$.
There are at most $k+1$ intervals, giving the claim
(\lean{SheetBudget.charging}).
\end{proof}

Every suffix word has fewer than $u$ forks, since $u$ forks would
admit the initial word. It has at most two runs longer than $j$,
since three would admit the cut. Encode the list of runs by a digit
one at each long position and $x+2$ for a remaining length $x$.
Use base $j+3$ with the first run at the units place and pad with
zeros to length $u$. This gives
at most $Q=(j+3)^u$ labels. A label with two long
positions gives a sheet using the two omitted lengths. A label with
one or zero long positions gives a line using the omitted length or
rank zero. Equal labels fix the fork count, so the required comparisons
follow from the run test.

With $B=a=Q$, Lemma~\ref{lem:sheets} bounds the next turn by
$b_{2Q+2}$. On the other hand from $u$ play two layers of three-fork
words $(1,x,y,z)$ and then $(0,x,y,z)$. The initial coordinate prevents
comparison across layers. By Lemma~\ref{lem:triple} their successive
next turns are
\[
                   5+b_{u-7},\qquad 4+b_{b_{u-7}-1}.
\]
If $j\le2^{u^2}$, then $Q\le 2^{u(u^2+1)}$ and $2Q+2<b_{u-7}-1$.
For the latter inequality use $b_n\ge2^{2^n}$ by induction and
$2^{u-7}>u(u^2+1)+3$ for $u\ge4096$. This contradicts optimality.
We have proved
\[
                             j>2^{u^2}.
\]

For the sharper estimate keep the same labels only for outsiders
$C_{\ge3}$ and let $k'$ count the distinct outside sheets actually
visited. Pad the cut word to three runs with trailing zeros. Adding
forks at the tip preserves the original as an embedded subtree. If
the padded word is $(a,b,c)$, then $a+b+c\le j$, and every two-fork
survivor has a deficient coordinate relative to this word. Fix its
first deficient position and value and use the other two coordinates
for a sheet, at most $j$ sheets in all. One additional sheet covers
one-fork words, and paths need only a line. Use $B=4Q$ and
$a_0=\lfloor j/4\rfloor$. Indeed $4Q\le 2^{j^2+2}\le b_{a_0}$, since
$u\le j$, $\log_2(j+3)\le j$ and $2^{a_0}\ge j^2+2$.
The number of sheets is at most $k'+j+1$, and at most $Q+1$ lines
are needed. Thus the original next turn is at most
\begin{equation}\label{eq:fine-sheets}
                         b_{\lfloor j/4\rfloor+j+k'+3}.
\end{equation}

\begin{proposition}\label{prop:combsplit}
For $u\ge4096$ and $w=u+P(u,C_{\ge3})$,
\[
                  P(u,C)=P(u,C_{\ge3})+P(w,C_{\le2}).
\]
\end{proposition}
\begin{proof}
Keep the prefix strictly before $j$ and let $g$ be the maximum length
of a continuation from $j$ using only outsiders. We first prove
$32k'\le g$. Choose one witness from each occupied outside sheet.
There are exactly two long runs in each witness. Divide every bounded
length by $8u$, retaining the quotient in its place. Pack the
remainders, increased by one, as digits in base $8u+2$, with one
in long positions and zero for padding to length $u$. The substituted
positions will identify which digits are for long runs. Call the
packed integer $h$. In both long positions substitute the same value
\[
                    \lfloor j/4\rfloor+32h+i,\qquad 0\le i<32.
\]
Since $8u+2\le2^{u/2}$ for $u\ge4096$, we have
$32h+i<32(8u+2)^u<2^{u^2}/16<j/16$. These substitutions decrease
both long runs. The total size is at most
$2u+j/8+2(j/4+j/16)\le j$, using at most $u$ bounded quotients.
Each retained quotient is at most $j/(8u)<\lfloor j/4\rfloor$.
The two substituted positions are recognizable as the only lengths
at least $\lfloor j/4\rfloor$. Their value determines $h$ and $i$,
and the quotients and remainders restore all bounded lengths, hence the sheet label.
Thus these $32k'$ words are distinct, have at least three forks, and
embed in their witnesses, so they are available after the prefix.
Order them by decreasing size, breaking ties arbitrarily. Equal-size
embeddings would be isomorphisms, so this is a legal continuation.
This is the compression argument of \lean{CombCompress.fund}.

Now suppose a suffix outsider exceeds size $j$. Shorten its runs one
step at a time at fixed fork count $f<u$. Sizes $j$ down to $2f+1$
give available outsiders in decreasing order. Hence also $g\ge j-2u$.
Together the two bounds imply
\[
 \lfloor j/4\rfloor+j+k'+3\le j+g-4,
\]
since $g-k'\ge31g/32\ge31(j-2u)/32\ge j/4+7$.
After an attaining continuation of length $g$, no previous term
enters a two-fork word. Play all three runs as free coordinates at
overhead five. Lemma~\ref{lem:triple} gives next turn
$2+b_{j+g-4}$, strictly exceeding \eqref{eq:fine-sheets}. This
contradiction proves affordability of all later outsiders. Apply
Lemma~\ref{lem:exchange} to the down-set $C_{\le2}$ in $C$
(\lean{VerifiedCombExchange.finalC2}).
\end{proof}

%% file: terminal.tex
\section{The last two exchanges}\label{sec:terminal}

Once at most two forks remain, the exact lengths from
Section~\ref{sec:schedules} determine the endpoint. We first evaluate
the game with at most one fork. This gives the comparison needed to
move all two-fork plays to the front.

\begin{lemma}\label{lem:one-fork-end}
For $z\ge2$ we have $z+P(z,C_{\le1})=2^z$.
\end{lemma}
\begin{proof}
Paths are ordered by their size, so from turn $t$ their maximum length
is $t$, attained by playing sizes $t,t-1,\ldots,1$. Suppose the first
path in a play has size $m$ and occurs at turn $j$. A later one-fork
comb of size $s$ has a path on $s-1$ vertices. Hence $s-1<m$ and
$s\le m\le j$. Lemma~\ref{lem:exchange} applies with paths as the
down-set.

For $z\ge3$ a one-fork comb with runs $(a,b)$ costs $3+a+b$.
Comparison at equal fork count and Lemma~\ref{lem:quadrant} give
\[
          t=z+P(z,C_{=1})=z+p_{z-3}=2^{z-1}.
\]
The paths double this next turn, as required. At $z=2$ no one-fork
comb fits initially, so the same exchange gives the path endpoint $4$.
\end{proof}

\begin{lemma}\label{lem:two-fork-exchange}
In a longest play in $C_{\le2}$ starting at $w\ge4096$, if the first
member of $C_{\le1}$ occurs at turn $j$, every later two-fork comb
has size at most $j$.
\end{lemma}
\begin{proof}
Let $Y$ be this first member, $R$ the sequence strictly after $Y$ and
$T=j+1+|R|$ the next turn after the play. Choose a one-fork comb
$(a,b)$ admitting $Y$ with $a+b\le j$. Take its own runs if $Y$ has
one fork, and take $(s,0)$ for a path of size $s$.

\smallskip
\noindent\emph{Bounding the suffix.}
Every one-fork word $(u,v)$ in $R$ has $u<a$ or $v<b$, since otherwise
it admits $Y$. Classify it by $u$ if $u<a$ and by $v$ otherwise,
keeping the two types of class distinct. These give at most $a+b$
lines, each with a single varying coordinate. Paths give one further
line, with size as coordinate.

A two-fork word in $R$ has at most one run longer than $j$. Indeed,
two such runs would accommodate $a$ and $b$, with a fork between
them retained for the fork of $(a,b)$. There are at most $(j+1)^3$
words with all runs at most $j$, each usable only once. For the other
words, a line is specified by the position of the long run and the
ordered values of the two remaining runs. Let $m$ denote the
number of these two-fork lines actually used in $R$.

On each line the varying coordinate is a strictly decreasing
nonnegative integer bounded by the turn of play. Order the lines by
first occurrence and let $h_i$ count the moves on line $i$.
Writing $B=(j+1)^3$, the first occurrence of line $i$ is no later
than $j+1+B+\sum_{\ell<i}h_\ell$. Consequently
$h_i\le j+2+B+\sum_{\ell<i}h_\ell$. Each line thus at most doubles
the running bound, and there are at most $j+1+m$ lines. We obtain
\begin{equation}\label{eq:terminal-lines}
              T+1\le \bigl(j+2+(j+1)^3\bigr)2^{j+1+m}.
\end{equation}

\smallskip
\noindent\emph{Continuing the prefix.}
Keep the prefix strictly before $Y$. Let $g$ be the greatest number
of consecutive two-fork moves that can follow this prefix from turn
$j$. Any two-fork triple below a two-fork word of $R$ is still
available after the prefix, by transitivity. Any collection of
distinct such triples of size at most $j$ can be played in decreasing
order of coordinate sum, with ties broken arbitrarily. Indeed, distinct
triples of equal sum are incomparable.

For each of the $m$ lines take a witness in $R$. If its fixed runs
are $u,v$, replace them by $\lfloor u/4\rfloor,\lfloor v/4\rfloor$,
and replace the long run in its original position by
\[
 c_i=\lfloor j/3\rfloor+16\bigl(4(u\bmod 4)+(v\bmod 4)\bigr)+i,
                    \qquad 0\le i<16 .
\]
The resulting sizes are bounded by $5+j/2+j/3+255\le j$.
Each triple is below its witness since the original long run exceeds
$j$. Moreover $c_i>\lfloor j/4\rfloor$, so its position is recoverable.
Subtracting $\lfloor j/3\rfloor$ recovers $i$ and the two discarded
remainders, hence both original fixed runs. All $16m$ triples are
distinct, giving $g\ge16m$.

Suppose now that some two-fork word in $R$ has size greater than $j$.
Shortening its runs one unit at a time gives available triples of
each size $j,j-1,\ldots,5$. Thus also $g\ge j-4$.

\smallskip
\noindent\emph{Comparing endpoints.}
Put $q=\lfloor j/8\rfloor$. Then $j+2\le8q+9\le2^q$ by induction
from $q=512$. In particular $j+2+(j+1)^3\le 2^{3q+1}$. Also
\[
 g-m\ge \frac{15g}{16}\ge\frac{15(j-4)}{16}> 2+3q.
\]
Equation~\eqref{eq:terminal-lines} now gives $T+1<2^{j+g}$.
Yet after the $g$ additional two-fork moves we may start an unrestricted
$C_{\le1}$ play at turn $j+g$, since every earlier tree has two forks.
Lemma~\ref{lem:one-fork-end} gives next turn $2^{j+g}$, contradicting
maximality.
\end{proof}

\begin{proposition}\label{prop:terminal}
For $w\ge4096$ the next turn in the game on combs with at most two
forks is
\[
                 w+P(w,C_{\le2})=4b_{w-3}.
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:two-fork-exchange} verifies the hypothesis of
Lemma~\ref{lem:exchange} for the down-set $C_{\le1}$ in $C_{\le2}$.
Thus we may first exhaust $C_{=2}$. Its words have size $5+x+y+z$
for runs $(x,y,z)$ and are ordered coordinatewise.
By Lemma~\ref{lem:triple} the resulting next turn is
\[
                t=w+P(w,C_{=2})=w+n_{w-5}=2+b_{w-4}.
\]
Lemma~\ref{lem:one-fork-end} gives
$w+P(w,C_{\le2})=t+P(t,C_{\le1})=2^{\,2+b_{w-4}}=4b_{w-3}$.
\end{proof}

{\raggedright
The suffix estimate is \lean{FinalCover.nativeCover}. The two bounds
on $g$ are \lean{FinalReserve.linesFund} and \lean{FinalReserve.sizeFund}.
The exchange and the exact lengths appear in
\lean{VerifiedFinalExchange.finalExchange},
\lean{TerminalAssembly.nextTwo} and \lean{TerminalAssembly.nextOne}.\par}

%% file: arithmetic.tex
\section{The height and the decimal suffix}\label{sec:arithmetic}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix $n\ge3$, set $q=n-1$ and choose any one of the remaining
colours $c$. Define the three turns
\begin{align*}
       W&=2+P_q(2,A_c),\\
       u&=W+P(W,N),\\
       w&=u+P(u,C_{\ge3}).
\end{align*}
These are successive endpoints of attained plays. The first is at
least $b_{250}+3$ by Lemma~\ref{lem:marked}, so in particular
$w\ge u\ge W\ge 2^{999}>4096$. The four reductions give
\begin{align*}
 \TREE(n)+1
   &=W+P(W)             &&\text{by Theorem~\ref{th:removal}}\\
   &=u+P(u,C)           &&\text{by Proposition~\ref{prop:noncomb}}\\
   &=w+P(w,C_{\le2})    &&\text{by Proposition~\ref{prop:combsplit}}\\
   &=4b_{w-3}           &&\text{by Proposition~\ref{prop:terminal}.}
\end{align*}
Set $h(n)=w$. The tower sequence is strictly increasing because
$x<2^x$ for every $x\in\N$. Hence this height is unique.

Open a game with $n+1$ colours by playing a singleton of the new
colour. An optimal old-palette play can follow one turn later,
so $\TREE(n+1)\ge1+\TREE(n)$. The displayed identity now implies
$h(n+1)>h(n)$.
\end{proof}

\begin{corollary}\label{cor:prime}
For $n\ge3$, $\TREE(n)$ is a composite Mersenne number divisible by
three. For $n\ge2$, $\TREE(n)+1$ is composite.
\end{corollary}
\begin{proof}
For $n\ge3$ put $E=2+b_{h(n)-4}$. Then $\TREE(n)+1=2^E$. Since
$E$ is even and greater than two, $2^E\equiv1\pmod 3$ and
\[
                 \TREE(n)=(2^{E/2}-1)(2^{E/2}+1)
\]
has two factors greater than one. The successor is a proper power
of two. At $n=2$ the successor is $4$.
\end{proof}

\subsection{Exact agreement}

Put $\ell_i=4b_i-1$ and let $v_p$ denote the $p$-adic valuation.
To determine the common decimal suffix, it suffices to find the
smaller of the valuations at two and five of $\ell_j-\ell_i$.

\begin{lemma}\label{lem:valuation}
For $1\le i<j$ the largest $k$ such that $10^k\mid\ell_j-\ell_i$
is $i-1$.
\end{lemma}
\begin{proof}
Put $D_i=b_{i+1}-b_i$. For $i\ge1$,
\[
 D_i=2^{b_{i-1}}\bigl(2^{b_i-b_{i-1}}-1\bigr),
 \qquad v_2(D_i)=b_{i-1}\ge i.
\]
All $D_i$ in this range are divisible by four. We also have
$v_5(16^m-1)=1+v_5(m)$ for $m>0$. Indeed, $v_5(16-1)=1$.
For $x\equiv1\pmod5$ the sum $1+x+\cdots+x^{a-1}$ is a unit
modulo five when $5\nmid a$, and is $5\bmod25$ when $a=5$,
by expanding $x=1+5t$. Factor the exponent into its power of five
and a factor prime to five.

Now $D_1=12$ and $D_{i+1}=2^{b_i}(16^{D_i/4}-1)$. Induction gives
$v_5(D_i)=i-1$. In
\[
               \ell_j-\ell_i=4\sum_{s=i}^{j-1}D_s
\]
the first summand alone has the least valuation at five. Every term
has valuation at two at least $i$. The result follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:digits}]
Apply Lemma~\ref{lem:valuation} with $i=h(n)-3$ and $j=h(m)-3$.
The exact precision is $i-1=h(n)-4$. For $k\le i-1$, the index
$k+1$ is at most $i$, so $\ell_i\equiv\ell_{k+1}\pmod{10^k}$,
by the same lemma or by equality of the indices. The pair $n=3$,
$m=4$ already fails to agree at the next place. This proves the
family assertion, including $k=0$.
\end{proof}

\subsection{Computing a finite suffix}

Since $h(3)-4\ge b_{250}-1$, every precision up to this bound is
guaranteed. For example, $\ell_2=63$ gives the units digit $3$ and
$\ell_3=262143$ gives the last two digits $43$. The last twenty
digits for every $n\ge3$ are
\[
                 \TREE(n)\bmod 10^{20}=94460301413731794943 .
\]
At one hundred places the common suffix, read across the line break,
is
\begin{center}
\ttfamily
76902755487609003760719594215570836484851313665144\\
98280582114787490400639413352394460301413731794943
\end{center}
For a short independent calculation, set $M=10^{100}$ and $r_3=65536$.
For $i=3,\ldots,100$ compute $r_{i+1}=2^{r_i}\bmod M$ and finally
$(4r_{101}-1)\bmod M$. To justify reducing the exponent, observe that
$4\cdot5^{99}$ divides $M$ and is Euler's totient of $5^{100}$.
Thus the residue of the exponent modulo $M$ suffices for the odd
part. For the even part $r_3\ge100$, and every subsequent residue
is a multiple of $2^{100}$ and a unit modulo five. It is therefore
positive and at least $100$. Both the true and reduced exponents
give zero modulo $2^{100}$ at each step. The Chinese remainder
theorem proves $r_i\equiv b_i\pmod M$ throughout.

%% file: formal.tex
\begingroup\small
\section{Formal statement and proof sources}\label{sec:formal}

The companion archive \lean{Uppercase-TREE-proof.zip} contains a
Lean~4.19.0 development with a pinned Mathlib revision. It uses two
presentations of the trees. One starts with the order of
Section~\ref{sec:game}. The other gives a numbered finite set with a
commutative, associative, idempotent meet operation for which the
predecessors of each vertex form a chain. In the latter presentation
$x\le y$ means $x\wedge y=x$, and the meet of all vertices is the
root. Conversely the order determines every meet. Passing between
presentations preserves all colours, vertex counts and allowed root
images. The formal equivalence holds for every attainable sequence
length before maxima are taken.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}p{.34\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Mathematical step & Selected Lean declarations\\
\midrule
Order and attainment & \lean{FriedmanOrderBridge.spectrum},
 \lean{FriedmanOrderBridge.maximumIff}, \lean{StandardTree.attained}\\
Marked play and code & \lean{Funding.witness}, \lean{MultiNative.lemma2},
 \lean{MultiReflection.reflects}\\
Removal of colours & \lean{MultiWarmup.warmupTo}, \lean{MultiGlobal.global},
 \lean{JointReview.colourRemoval}\\
One-colour exchanges & \lean{GlobalComb.exchange},
 \lean{VerifiedCombExchange.finalC2}, \lean{VerifiedFinalExchange.finalExchange}\\
Triples and endpoint & \lean{DynamicLex.antichainBound}, \lean{TerminalAssembly.terminal}\\
Tower and height & \lean{TREEn.front}, \lean{TREEn.friedman},
 \lean{PublicationPrep.uniqueHeight}, \lean{PublicationPrep.heightStrict}\\
Primality and digits & \lean{FinitePrimality.noPrimeTree},
 \lean{FinitePrimality.noPrimeSuccessor}, \lean{JointReview.common},
 \lean{JointReview.boundary}, \lean{SharpFive.All.hundred}\\
\bottomrule
\end{tabularx}
\end{center}

The proof here follows the colour reduction in \lean{MultiGlobal}.
The archive contains a second implementation in \lean{FiniteAbsorption}.
Both use the same basic encoding strategy and share the one-colour
argument. Their heights agree by \lean{JointReview.heightAgreement}.
Neither route uses a numerical estimate of the unknown height beyond
the proved lower bound.

The source edition is \lean{1.0.0-rc1}, commit
\lean{9ee5e48e06eb868be19577b70ce8b858c5b86f43}.
In the extracted project, run the first three commands in order.
Run the fourth only after all three have succeeded.
\begin{quote}
\small\ttfamily
lake exe cache get\\
lake build TreeResults\\
lake env lean src/TreeResults.lean\\
lake env lean controls/ChangedBoundary.lean
\end{quote}
The last command should fail by type mismatch. It changes the exact
precision criterion from $k+4$ to $k+3$. The archived inspection log
reports only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}
for the main order theorem.

The companion's \lean{claim-map.tsv} gives source locations and
statement text. The script \lean{check.py} checks archive integrity,
compares these statements with the sources and recomputes the
twenty- and hundred-place residues. This checks the calculation
conditional on the tower formula. Establishing the formula requires
the preceding arguments. The saved Lean logs pertain to the formal
sources and do not certify this exposition.

\paragraph{Availability and licensing.}
The paper and its \LaTeX{} source are distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The original Lean code and accompanying Python script are distributed
under the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.
Dependencies retain their own licences. The preprint and both
source packages are available at
\url{https://tree-arithmetic-barstein.barstein.chatgpt.site/}.
\endgroup